\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}

\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Pp}{\mathbf P}
\title{Genus profiles and inertia in multivariable function-field towers}
\author{RequireBuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In a finitely ramified geometric $\Z_p^d$-extension of a global function field, a natural growth bound on the standard-layer genera gives a continuous directional leading coefficient. The coefficient is a projective $p$-adic cosine transform and recovers exactly the set of rational inertia spans. We characterize the possible profiles and realize each on any fixed curve of $p$-rank at least $d$ after a finite constant extension. The least universal base genus is $d$. An arithmetic denominator condition on the profile determines exactly which common eventual quasipolynomial periods can be realized simultaneously on all sublattices.
\end{abstract}

\section{Statements}
Fix $G=\Z_p^d$, $E=G\otimes\Q_p$, $D=\operatorname{Hom}(G,\Z_p)$, $D_{\Q}=E^*$, with $|p|_p=p^{-1}$. Let $X$ be a smooth projective geometrically connected curve over a finite field $k$ of characteristic $p$. Take a marked $G$-tower over its function field, ramified at finitely many closed points and with unchanged full constants at every level. For any nonzero $\Z_p$-submodule $B\subset D$ of rank $r$, let $g_B(n)$ be the genus of the intermediate field whose character group is $(p^{-n}B+D)/D$ and $q_B(n)$ its degree. By Smith form $q_B(n)=c_Bp^{rn}$ eventually. Write $g_a=g_{\Z_p a}$ for primitive $a$ in $D$. For a nonzero subspace $V\subset E$, let $\Lambda_V=V\cap G$ and let $\sigma_V$ be normalized primitive Haar measure on $\Lambda_V$, pushed forward to $\Pp(V)$. Choose a primitive representative $x_\xi$ for each $\xi\in\Pp(E)$; $|a(x_\xi)|_p$ is independent of this choice.

\begin{theorem}[Classification and recovery]\label{class}
If $g_D(n)=O(p^{(d+1)n})$, the limit
\[
 F(a)=\frac{p+1}{p}\lim_n \frac{2g_a(n)}{p^{2n}}
\]
exists for every primitive $a$. Its extension by $F(ta)=|t|_pF(a)$ and $F(0)=0$ is continuous, and
\[
 \lim_n\frac{2g_B(n)-2}{q_B(n)p^n}=\int_B F(a)\,da .
\]
Here $da$ is probability Haar measure. There is a unique representation
\[
 F(a)=\int_{\Pp(E)}|a(x_\xi)|_p\,d\mu(\xi),\qquad
 \mu=\sum_{V\in\mathcal V} f_V\sigma_V,
\]
where $\mathcal V$ is a finite set of distinct nonzero subspaces spanning $E$ and $f_V$ is everywhere positive and locally constant. The set $\mathcal V$ is exactly the set of distinct $\Q_p I_v$, for the ramified inertia groups $I_v$. A dense set of primitive directions therefore suffices to recover these spans. This does not recover ramification locations, repetition of spans or integral inertia lattices.
\end{theorem}

\begin{theorem}[Realization and minimum genus]\label{real}
Every profile in Theorem~\ref{class} is realizable. Any fixed base curve of $p$-rank at least $d$ suffices after a finite constant extension. The branch points can all be rational and
\[
 (2g_B(n)-2)/q_B(n)=p^n\int_B F(a)\,da+O(1)
\]
uniformly in $B$ and $n$. Finitely many profiles may be realized on the same base and over the same finite constant field with disjoint branch sets. The minimum genus of a base curve which works for every profile is $d$.
\end{theorem}

\begin{theorem}[Exact common periods]\label{period}
Let $P\ge1$ and $R_P=(p^P-1)^{-1}\Z[1/p]$. For an admissible profile $F$ the following are equivalent:
\begin{enumerate}
\item $F(a)\in R_P$ for all primitive $a\in D$.
\item Some realization has $g_a(n)$ eventually a polynomial in $p^n$ with rational coefficients on each residue class modulo $P$, for every primitive $a$.
\item A realization as in Theorem~\ref{real} has, for every $B$ of rank $r$ and sufficiently large $n$,
\[
 g_B(n)=A_Bp^{(r+1)n}+b_B(n)p^{rn}+\sum_{i=1}^r C_{B,i}p^{(r-i)n},
\]
with rational constants $A_B,C_{B,i}$ and rational $b_B(n)$ of period dividing $P$.
\end{enumerate}
A common period exists exactly when $F$ is rational-valued. In that case the prime-to-$p$ parts of the reduced denominators of $F(D)$ have finite least common multiple $M$, and the least realizable common period is $\operatorname{ord}_M(p)$, understood as $1$ for $M=1$. This is a claim about possible realizations, not the period of an arbitrary tower.
\end{theorem}

\section{Unit coordinates and conductor asymptotics}
At a place $v$ write the local field as $k_v((T))$ and choose an $\F_p$ basis $(\theta_l)$ of $k_v$. The principal unit group is the product of copies of $\Z_p$ with generators $u_{m,l}=1-\theta_l T^m$ for $m\ge1$, $p\nmid m$. The depth of a nonidentity product with exponents $b_{m,l}$ is the smallest $mp^{v_p(b_{m,l})}$ occurring. Indeed each depth specifies $m$ and the valuation uniquely, and the leading coefficients are Frobenius powers of the given basis, so do not cancel. Successively canceling coefficients proves surjectivity of the product parametrization. Write $z_{m,l}\in G$ for the reciprocity images. They tend uniformly to zero with $m$. By local reciprocity and the unit filtration, the Swan conductor of $a/p^n$ at $v$ is
\begin{equation}\label{swan}
 s_{v,n}(a)=\max_{v_p(a(z_{m,l}))<n} mp^{n-1-v_p(a(z_{m,l}))}.
\end{equation}
The empty maximum is zero. The Artin conductor is $c_{v,n}=s_{v,n}+1_{s_{v,n}>0}$, since nontrivial tame inertia of $p$-power order is impossible. The conductor--discriminant formula and Riemann--Hurwitz give
\begin{equation}\label{rh}
 \frac{2g_B(n)-2}{q_B(n)}=2g_X-2+\sum_v\deg(v)\int_B c_{v,n}(a)\,da .
\end{equation}
The measure maps to uniform measure on the finite character group. Compare the rank-one formulas in \cite[Proposition~3.3 and Theorem~4.1]{KW}; no identification with Witt coordinates is needed.

For each nonzero maximum of $s_{v,n}$ on $D$, its strict sublevel set is a proper open subgroup (the simultaneous vanishing conditions at the maximizing depth), of measure at most $1/p$. The growth hypothesis and \eqref{rh} therefore bound all $s_{v,n}$ by $Cp^n$ on $D$. Thus
\[
 N_v(a)=\lim_n p^{-n}s_{v,n}(a)
       =\sup_{m,l}\frac{m}{p}|a(z_{m,l})|_p
\]
is a continuous homogeneous ultrametric seminorm with kernel $(\Q_p I_v)^\perp$. Boundedness on a basis implies continuity by the ultrametric inequality. The spans of inertia generate $E$: otherwise there is a nontrivial geometric unramified $\Z_p$ quotient, contrary to finiteness of the degree-zero divisor class group. Dominated convergence in \eqref{rh} gives the normalized limit with $F=\sum_v\deg(v)N_v$. In rank one, the integral of $|t|_p$ on $\Z_p$ is $p/(p+1)$.

\section{Projective measures and uniqueness}
A homogeneous ultrametric norm on $V^*$ has, modulo powers of $p$, finitely many positive values $1\le r_1<\cdots<r_h<p$: the norm is bounded above and below on a lattice unit sphere, and hence locally constant there. Its balls of radius $r_i$ are lattices. Let $H_i$ be the lattice norm with that unit ball. At a vector of norm $r_j$, $H_i$ is $1$ for $j\le i$ and $p$ otherwise. Consequently the norm is $\sum_i\lambda_i H_i$, where $\lambda_i=(r_{i+1}-r_i)/(p-1)$ for $i<h$ and $\lambda_h=(pr_1-r_h)/(p-1)$. All coefficients are positive. Each $H_i$ is $H_L(a)=\max_{x\in L}|a(x)|_p$ for a dual lattice $L\subset V$. Allowing an overall power-of-$p$ rescaling, assume $L\subset\Lambda_V$. The integral of $|a(x)|_p$ on $L$ is $pH_L(a)/(p+1)$ by its one-dimensional linear image. Put $r=\dim V$ and $m_L(\xi)=\min\{j\ge0:p^j x_\xi\in L\}$. Summing shells shows that the density of the projective measure for $H_L$ relative to $\sigma_V$ is
\begin{equation}\label{density}
 \frac{p+1}{p}[\Lambda_V:L]\frac{1-p^{-r}}{1-p^{-(r+1)}}
       p^{-(r+1)m_L(\xi)} .
\end{equation}
It is positive locally constant. This proves existence for the norms $N_v$.

For injectivity, allow a finite signed measure $\mu$ and extend it radially to a locally finite signed measure $\nu$ on $E\smallsetminus\{0\}$ by
\[
 \int h\,d\nu=\int_{\Pp(E)}\sum_{j\in\Z}p^{-j}
      \int_{\Z_p^\times} h(p^{-j}u x_\xi)\,d^\times u\,d\mu(\xi).
\]
For an additive character $\psi$ of conductor $\Z_p$, changing the shell index gives
$\int(1-\psi(a(y)))\,d\nu(y)=C_p\int |a(x_\xi)|_p\,d\mu(\xi)$.
Here $C_p>0$ by averaging over the symmetric units; each real summand is nonnegative and shell $j=1$ is nonzero. The negative tail vanishes uniformly for $a$ on compact sets, and the positive tail is absolutely summable. If the transform vanishes, multiply by the inverse Fourier transform of a locally constant compactly supported $h$ vanishing near zero and integrate. Fubini and Fourier inversion give $\int(h(0)-h(y))d\nu(y)=0$, hence $\nu=0$, and projection of the primitive shell gives $\mu=0$. For distinct subspaces the measures $\sigma_V$ are mutually singular: every proper linear subspace has Haar measure zero in its containing space. Thus finitely many components are separately unique, and their locally constant densities are pointwise unique. This completes Theorem~\ref{class}; compare \cite{AB} for related nonarchimedean cosine transforms.

\section{Positive inverse and denominators}
Fix a space $V$, with $\Lambda=\Lambda_V$, $r=\dim V$, and positive locally constant density $f$. Rank one is immediate. For $r\ge2$, take the primitive projective residue cells $J_t$ modulo $p^t$. For representatives $x_i$ let $L_i=\Z_p x_i+p^t\Lambda$. If $s(i,j)$ is the largest depth, between $0$ and $t$, at which two cells agree, then $m_{L_i}(x_j)=t-s(i,j)$. Formula \eqref{density} gives the density matrix, up to a common positive factor,
\[
 A_{ij}=p^{-(r+1)(t-s(i,j))}.
\]
The row sum $S_t$ is constant. The count of cells at $t-s=l\ge1$ is at most $2p^{(r-1)l}$: every cell of positive depth has exactly that many descendants without the factor two, and the total number at depth $t$ is $p^{(r-1)(t-1)}(p^r-1)/(p-1)$. Hence $\|A-I\|_\infty\le2\sum_{l\ge1}p^{-2l}\le2/3$, so $\|A^{-1}\|_\infty\le3$. If $f$ is constant on cells modulo $p^b$, then $\|Af-S_t f\|_\infty\le4\|f\|_\infty\sum_{l>t-b}p^{-2l}\to0$. Since $\min f>0$ and $1\le S_t\le5/3$, the entries of $A^{-1}f$ are positive for large fixed $t$. This also holds for small perturbations at that fixed depth. In particular every component of $F$ is a finite positive sum of lattice norms.

To control coefficients let $R=R_P$ or $\Q$ and assume $F$ is $R$-valued. The component $F_V$ on the dual of $V$ is also $R$-valued. Indeed induct on the annihilators $W=V^\perp$ in decreasing order of dimension. At $W\ne0$ choose $w\in W$ avoiding every other annihilator not containing $W$. For any $b\in E^*$ the difference $F(w+p^k b)-F(w)$ at large $k$ has no contribution from these avoided kernels, by local constancy off each kernel. Remove the already known components whose kernels strictly contain $W$; the difference left is $p^{-k}F_V(b)$. The case $W=0$ follows by subtracting the other components.

We need a positive sum of norms of the form
\begin{equation}\label{norm}
 H(a)=\max_i c_i|a(e_i)|_p,\qquad c_i\in R_{>0},
\end{equation}
where $(e_i)$ is a vector-space basis in $\Lambda$. Keep the precision $t$ from the positive inverse. On each primitive dual cell $j$, choose dual coordinates $(x,y)$ so that the cell is $x\equiv0\bmod p^t$, $y\in\Z_p^\times$. Add a small positive auxiliary norm $\max(B_j\|x\|_p,A_j|y|_p)$ with
$B_jp^{-t}<A_j<B_jp^{1-t}$ and both coefficients in $R$. Varying $A_j$ within the interval changes only the value on cell $j$ on the primitive dual sphere. Such a norm is a positive combination of the two lattice norms at the interval endpoints: after scaling, their values on primitive vectors are identical off cell $j$ and on that cell they are the two endpoints. The corresponding primal lattices contain $p^t\Lambda$, so their densities are constant at depth $t$. After subtracting all the small auxiliary densities, the positive inversion still works with the fixed lattices. Approximate its coefficients by positive elements of $R$, which is dense in $\mathbb R$. Each dual-cell error belongs to $R$ because lattice norm values are powers of $p$. Correct it independently by changing $A_j$ in its open interval. This gives the exact decomposition \eqref{norm}. For arbitrary real coefficients the positive lattice decomposition already gives \eqref{norm}. If $F$ is rational-valued, each component takes finitely many rational values on its primitive dual sphere. Scaling by powers of $p$ and summing finitely many components gives the claimed finite prime-to-$p$ denominator bound for $F(D)$.

\section{Prescribing local maps and periods}
For each summand \eqref{norm}, reserve a rational point and put $L=\sum_i\Z_p e_i$. Leave unit generators of degree $m\le B_0$ for a later correction, whose images may be chosen in $p^{K_0}L$, where $B_0p^{-1-K_0}<\min_i c_i$. Choose pairwise disjoint intervals $[C_i,C_i+p)$ of positive reals, far enough to have $p\min_i C_i>\max_i(C_i+p)$. For $h$ large choose the unique $b_{i,h}$ in the interval with $m_{i,h}=c_i p^h-b_{i,h}\equiv1\bmod p$, an integer greater than $B_0$. For a sufficiently late common starting level $h_0>K_0$ these indices are all distinct: a bounded difference in the large terms $c_i p^h$ forces bounded $h-h'$, and each nonzero difference at fixed $h-h'$ grows unboundedly; at equality the intervals separate the corrections. Send $u_{m_{i,h},1}$ to $p^{h-1}e_i$, and the other high generators to zero. This gives a continuous map with rational image span $V$.

For $k_i=v_p(a(e_i))$, omit zero coordinates. Formula \eqref{swan} makes the contribution of coordinate $i$ the maximum of
\[
 c_i p^{n-k_i}-b_{i,h}p^{n-k_i-h}\qquad(h_0\le h\le n-k_i).
\]
It occurs at the last index by the chosen interval separation. Absent high contributions have bounded $c_i p^{n-k_i}$. The low correction contributes at most $B_0p^{n-1-K_0}\max_i|a(e_i)|_p$, strictly below $p^nH(a)$ for nonzero restrictions. Thus $0\le p^nH(a)-s_{v,n}(a)\le C$ uniformly in $n,a$. If the $c_i$ lie in $R_P$, the $b_{i,h}$ are eventually $P$-periodic, since $c_i(p^P-1)p^h\in p\Z$ eventually. For a primitive coordinate vector in $L^*$ the possible winning $k_i$ are uniformly bounded; distinct leading values are separated and ties compare only the bounded periodic corrections. Nonzero Swan eventually gives Artin conductor
\[
 c_{v,n}(a)=p^nH(a)+\gamma(a,n\bmod P)
\]
with a uniform starting level and finite residue precision on primitive coordinates. For arbitrary nonzero coordinates divide by the maximal common power $p^j$ and replace $n$ by $n-j$; conductors are zero for $n-j\le0$.

\section{Global realization and minimal genus}
Take a fixed curve of genus $g$ and $p$-rank $\rho\ge d$, and set $B_0=2g$. Choose $K_0$ to work for all local prescriptions. Their lattices sum to an open subgroup, so choose $h$ with $p^hG\subset\sum_v L_v$. After enlarging the finite constant field, choose the required distinct rational points $S$ and an extra rational point outside $S$, and make all geometric $p^{K_0+h+1}$-torsion of the Jacobian rational. Its finite group of rational $p$-primary points is then $A=\bigoplus_{i=1}^{\rho}\Z/p^{k_i}$ with $k_i\ge K_0+h+1$.

The pro-$p$ degree-zero ray class group with modulus supported on $S$ and unbounded depths has a sequence
\[
 0\longrightarrow\prod_{v\in S} U_v^1 \longrightarrow C\longrightarrow A\longrightarrow0.
\]
Indeed divisor classes may be moved off $S$, and in the usual finite-modulus ray sequence the constants and residue-field units have prime-to-$p$ order. Taking the inverse limit gives the sequence. Represent the cyclic generators by degree-zero divisors $D_i$ off $S$ and choose $f_i$ with $\operatorname{div}(f_i)=p^{k_i}D_i$. The lifts $y_i\in C$ have precisely the relations $p^{k_i}y_i=(u_{v,i})_v$ in the kernel, where the $u_{v,i}$ are the principal-unit parts of $f_i$ (or inverses in the opposite reciprocity convention).

At each $v\in S$, the low-degree coordinates $m\le 2g$ of the $u_{v,i}$ are independent modulo $p$. Otherwise choose coefficients $0\le a_i<p$ for a nonzero relation and put $f=\prod_i f_i^{a_i}$. It is not a $p$-th power, as division of its divisor by $p$ gives a nonzero combination of the basis $p^{k_i-1}[D_i]$ in $A[p]$. Thus $df/f\ne0$. It is globally regular because all divisor multiplicities of $f$ are divisible by $p$. The proposed low relation means that at $v$, $f$ is the product of a constant, a local $p$-th power and a unit in $1+T^{2g+1}k[[T]]$; hence $df/f$ vanishes to order at least $2g$, exceeding the degree $2g-2$ of a nonzero regular differential. This contradiction proves independence.

Choose target images $g_i\in G$ for the $y_i$, the first $d$ forming a basis and others zero. Write $p^{k_i}g_i=\sum_v l_{v,i}$ with $l_{v,i}\in p^{K_0}L_v$ using the depth choice. The high coordinates of each $u_{v,i}$ already contribute in $p^{K_0}L_v$. The independent low coordinates extend to a $\Z_p$-basis, so each local map can be corrected on the low generators within $p^{K_0}L_v$ to obtain exactly $l_{v,i}$. The map of $C$ is thereby defined by all relations, continuous and surjective. Send the extra rational point to zero to extend along the degree splitting; the corresponding class fields have fixed constants since that point is split. All branch points lie in $S$, and the uniform estimate of Theorem~\ref{real} now follows from \eqref{rh}. Finitely many prescriptions use a common finite constant extension with disjoint rational sets $S$; this does not assert linear disjointness of the resulting towers.

For necessity of the genus bound, take $F(a)=\epsilon\max_i|a_i|_p$ with $0<\epsilon<1/p$. Ramification in the first standard layer would give a primitive character nonzero on inertia and then $F(a)\ge1/p$ by \eqref{swan}. Thus the first layer is a geometric unramified $(\Z/p)^d$-extension. This requires $p$-rank at least $d$, so genus at least $d$. Ordinary curves of genus $d$ exist over finite fields: in odd characteristic use \cite[Example~24]{VB}, descending from the algebraic closure; in characteristic two an Artin--Schreier double cover with $d+1$ simple poles has both genus and $p$-rank $d$ by \cite[Lemma~2.6]{PZ}. This proves Theorem~\ref{real}.

\section{Period criterion and consequences}
For primitive $a$, let $T_n(a)=\sum_v\deg(v)c_{v,n}(a)$. Character counting by exact order in \eqref{rh} gives
\[
 T_n(a)=\frac{2g_a(n)-2g_a(n-1)}{(p-1)p^{n-1}}-(2g_X-2).
\]
If the genus has common-residue polynomial descriptions with period $P$, their quadratic coefficients are all $pF(a)/(2(p+1))$ by Theorem~\ref{class}. Thus $T_n(a)=p^nF(a)+b(n)+O(p^{-n})$ with rational $F(a)$ and $P$-periodic $b$. The integer difference $T_{n+P}-T_n$ is asymptotic with vanishing error to $(p^P-1)p^nF(a)$; bounded denominators force the latter to be integral for all large $n$. This proves the necessary condition.

For sufficiency use the local periodic prescription and its global realization. At each place let $B'$ be the restriction of $B$ to $L^*$, of rank $s$; it contributes zero if $s=0$. Otherwise its primitive elements have uniformly bounded divisibility in $L^*$ by Smith form. Their conditional mean conductor is eventually $h_n=\alpha p^n+\gamma(n)$ with rational $\alpha$ and rational $P$-periodic $\gamma$, by the finite residue precision of the local formula. The mean on all $B'$ obeys
\[
 H_n=(1-p^{-s})h_n+p^{-s}H_{n-1}.
\]
It has a particular solution consisting of a rational multiple of $p^n$ and a rational $P$-periodic sequence (iterate $P$ times and divide by $1-p^{-sP}$), and a homogeneous term proportional to $p^{-sn}$. Substitution in \eqref{rh} gives the claimed exponents. The denominator characterization in Theorem~\ref{period} follows. In particular $P=1$ is feasible exactly when $(p-1)F(D)\subset\Z[1/p]$.

\paragraph{Examples.}
For $d=2$ a positive multiple of the maximum norm forces every ramified inertia to be open. Adding $b|a_1|_p$ for any $b>0$ forces an additional inertia span along the first axis, by uniqueness of the atomic part. The profile $\max_i|a_i|_p/(p^P-1)$ has least realizable period $P$, since $p^j-1<p^P-1$ for $0<j<P$. A positive irrational multiple of the norm is realizable with uniform bounded error as above but cannot admit any common quasipolynomial period.

\paragraph{Closure.}
The uniform closure on primitive directions is the transform of all finite positive measures on $\Pp(E)$, including zero. It is unchanged if restricted to period-one realizations. Indeed the Haar average over $D$ equals $p/(p+1)$ times the total measure mass. Uniform convergence therefore gives bounded mass, and compactness gives a weakly converging subsequence. Conversely approximate any positive measure by finite sums of cell-representative atoms, then approximate the masses by nonnegative elements of $R_1$. Add arbitrarily small positive masses on the coordinate axes to span $E$. Uniform continuity of the transform kernel gives uniform convergence, and Theorem~\ref{period} applies to these approximants.

\paragraph{Genus stability versus conductor stability.}
For comparison with \cite[Proposition~4.4]{KW}, on $\mathbb P^1$ at infinity send $u_{p^j-1,1}$ to $p^{j-1}$ for every $j\ge1$ and all other units to zero. The degree-zero class group is trivial and the above split-point construction applies directly. The Swan conductor at level $n$ is $p^n-1$, so the Artin conductor is $p^n$ and
\[
 2g_n-2=-2p^n+\frac{p(p^{2n}-1)}{p+1}.
\]
Thus a polynomial genus formula does not in itself force the form $1+a p^n$ for the individual conductor appearing in that proposition. The comparison is not used in any proof above.

\noindent AI tools used: ChatGPT
\end{document}